\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.12in,top=1.02in,bottom=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{graphicx,booktabs,array,microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\definecolor{ink}{HTML}{163858}
\definecolor{sea}{HTML}{00665F}
\definecolor{ocher}{HTML}{A54B14}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=ink,bookmarksnumbered=true,pdfauthor={Mingchang Liu}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\author{Mingchang Liu}
\date{}
\title{Spectral points for LOCC that distinguish\\ a state from its complex conjugate}
\hypersetup{pdftitle={Spectral points for LOCC that distinguish a state from its complex conjugate}}
\begin{document}
\maketitle
\begin{abstract}
A pure state and its complex conjugate have identical Schmidt coefficients across every bipartition. We construct, for each \(0<\alpha<1\), two points of the four-party LOCC spectrum that agree on unit vectors flat on three specified cuts but order the Higuchi--Sudbery state and its conjugate oppositely. Their values are computable from the order and the state. We prescribe different matrix norms on successive arcs of a circle. The order of the arcs determines a phase visible on a second cut. For conversions in either direction by separable operations, success probability times conditional squared fidelity decays exponentially at every output-to-input ratio of at least \(0.895\).
\end{abstract}

\section{Introduction}

Consider four laboratories, each holding one qubit. Put
\[
 C_1=|0011\rangle+|1100\rangle,\qquad
 C_2=|0101\rangle+|1010\rangle,\qquad
 C_3=|0110\rangle+|1001\rangle
\]
and let
\begin{equation}\label{eq:M}
 M=\frac{C_1+\omega C_2+\omega^2 C_3}{\sqrt6},
 \qquad \omega=e^{2\pi i/3}.
\end{equation}
Exchanging laboratories 3 and 4 takes \(M\) to its complex conjugate
\(\bar M\). Suppose instead that the laboratories keep their labels.
How many copies of \(\bar M\) can they obtain from \(n\) copies of \(M\)
by local operations and classical communication (LOCC)?

Every bipartite comparison permits conversion at rate one. Indeed, on grouping
the laboratories into two sides, the two states have identical Schmidt
coefficients and hence differ by unitaries on the two sides.
For this pair one can even merge just two laboratories. The complementary
two-qubit marginal is real, as one sees from \eqref{eq:M}, so uniqueness of
purification gives a unitary on the merged laboratory.
For \eqref{eq:M} the single-qubit states are maximally mixed, and the
squared Schmidt coefficients across each balanced cut are
\(1/2,1/6,1/6,1/6\). Higuchi and Sudbery introduced this example
in their study of average two-qubit entropy \cite{HS}. Lewis
\cite[Theorem~1 and Remark~5]{Lewis} identifies the two local unitary orbits of \(M,\bar M\)
as the maximizers of that entropy.

The freedom to act jointly on each side of a cut is essential. To state the
loss without assuming a deterministic protocol, write \(p\) for the probability
of acceptance. On acceptance keep \(m\) qubits per laboratory,
discarding any other outputs locally. For the normalized state
\(\rho\) of these \(4m\) qubits let
\(F=\langle\bar M^{\otimes m}|\rho|\bar M^{\otimes m}\rangle\).
Thus \(F\) is squared fidelity. Put \(pF=0\) when \(p=0\).
A separable operation here is given by product Kraus operators
\(K_j=\bigotimes_i K_{ji}\) with \(\sum_j K_j^*K_j\le I\).
This includes the accepted branches of an LOCC protocol.

\begin{theorem}\label{thm:rate}
In either direction between \(M\) and \(\bar M\), separable conversion
of \(n\) copies to \(m\) copies satisfies
\[
 \begin{aligned}
 m/n\ge 9/10 &\quad\Longrightarrow\quad pF\le \exp(-n/2500),\\
 m/n\ge179/200 &\quad\Longrightarrow\quad pF\le \exp\bigl(-n/(2\cdot10^9)\bigr).
 \end{aligned}
\]
\end{theorem}

At ratio \(0.895\) the second estimate forces \(p\) to decay
exponentially whenever \(F\) stays bounded away from zero.
The first gives a substantially larger exponent for the slightly higher
ratio \(0.9\). Neither estimate asserts an optimal conversion rate.

\subsection{What distinguishes the states?}

No function of the individual Schmidt spectra distinguishes these two states.
The tests we construct belong to the asymptotic spectrum of LOCC
transformations of Jensen and Vrana \cite{JV}. We recall the conventions.
A tensor \(x\) is a vector in a finite tensor product of complex Hilbert spaces,
with fixed party labels and arbitrary positive finite local dimensions. It need not be
normalized. When taking \(x\otimes y\) we group the factors at each laboratory.
In \(x\oplus y\) the two summands occupy orthogonal subspaces at \emph{every}
laboratory. Vectors related by local isometries have the same value.

A spectral point of order \(\alpha\) is a nonnegative function \(f\) on
these tensors, additive under \(\oplus\), multiplicative under \(\otimes\),
normalized by \(f(1)=1\), and monotone under exact LOCC transformations
of unnormalized pure states. Its scalar convention is
\(f(\sqrt c\,x)=c^\alpha f(x)\) for \(c\ge0\). In our construction
\begin{equation}\label{eq:instr}
 \sum_j f(K_jx)^{1/\alpha}\le f(x)^{1/\alpha}
\end{equation}
for every separable operation. A pure accepted output \(y\ne0\) means
\(\sum_j |K_jx\rangle\langle K_jx|=|y\rangle\langle y|\).
For a unit input, \(\|y\|^2=p\). The rank-one identity gives
\(K_jx=c_jy\) with \(\sum_j|c_j|^2=1\). Hence
\(f(y)\le f(x)\). In particular \eqref{eq:instr} implies the
two-projection criterion of \cite[Theorem~3.1]{JV}.

Write \(12\) for the cut \(12|34\), \(23\) for \(23|14\), \(13\) for \(13|24\), and \(1\) for
\(1|234\). A unit vector is \emph{flat on a cut} if its nonzero Schmidt
coefficients there are equal. Let \(D_b(x)\) denote its Schmidt rank on
cut \(b\).

We assign norms to arcs of a circle (Figure~\ref{fig:order}).
For \(\alpha\ge1/2\), split the length assigned to trace norms
among three cuts. Half goes to \(12\), a small fraction to \(23\)
and the rest to \(1\). Below \(1/2\) a filter adds weight to cut
\(1\). In coordinates \((12,23,1)\), put
\[
 \theta=\left(\tfrac12,\tfrac1{120000},\tfrac12-\tfrac1{120000}\right),
 \qquad
 \theta(\alpha)=
 \begin{cases}
 \theta&\alpha\ge1/2,\\
 \dfrac{\alpha}{1-\alpha}\theta+
 \dfrac{1-2\alpha}{1-\alpha}(0,0,1)&\alpha<1/2 .
 \end{cases}
\]

\begin{theorem}\label{thm:main}
For every \(0<\alpha<1\) there is a spectral point \(f_\alpha\) of order \(\alpha\)
on all finite four-party pure tensors satisfying \eqref{eq:instr} and
\begin{equation}\label{eq:gap}
 \log f_\alpha(\bar M)-\log f_\alpha(M)>
 \frac{\min\{\alpha,1-\alpha\}}{60000}\log\frac{25}{24}.
\end{equation}
The distinct points \(f_\alpha\) and \(x\mapsto f_\alpha(\bar x)\)
have computable values given computable coordinates and order.
On every unit vector flat on the three indicated cuts both equal
\begin{equation}\label{eq:flat}
 \prod_{b\in\{12,23,1\}}D_b(x)^{(1-\alpha)\theta_b(\alpha)} .
\end{equation}
\end{theorem}

In particular the two points agree on every product of bipartite
maximally entangled states shared between pairs of laboratories.
On the unit state \(d^{-1/2}\sum_{i=1}^d |iiii\rangle\) they both
take the value \(d^{1-\alpha}\), since all three ranks are \(d\).
The weights in \eqref{eq:flat} are chosen for a proof of strict separation.
The small weight on \(23\) lets us control the sign of a phase by elementary
estimates. The tests for Theorem~\ref{thm:rate} use different
weights. Section~\ref{sec:rate} gives, in particular, a point \(f\)
with \(0<\log f(M)<0.895\log f(\bar M)\).

\begin{figure}[tb]\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\def\R{1.1}
\tikzset{c12/.style={ink,line width=3pt},
c1/.style={sea,line width=3pt,dash pattern=on 5pt off 1.5pt},
hil/.style={black!38,line width=2.5pt}}
\draw[hil] (0,0) circle (\R);
\draw[c12] (0:\R) arc (0:120:\R); \draw[c1] (120:\R) arc (120:240:\R);
\draw[ocher,line width=.8pt] (120:\R) circle (.15);
\draw[->,black!74] (20:.65) arc (20:80:.65); \fill (0,0) circle (1.2pt);
\node[ink] at (60:1.5) {$12$}; \node[sea] at (180:1.45) {$1$};
\node[black!74] at (300:1.6) {Hilbert}; \node[anchor=west] at (0:1.15) {$0$};
\node[ocher] at (120:1.5) {$J$}; \node at (0,-2.04) {(a) $f_\alpha$};
\begin{scope}[xshift=3.86cm]
\draw[hil] (0,0) circle (\R);
\draw[c12] (240:\R) arc (240:360:\R); \draw[c1] (120:\R) arc (120:240:\R);
\draw[ocher,line width=.8pt] (240:\R) circle (.15);
\draw[->,black!74] (20:.65) arc (20:80:.65); \fill (0,0) circle (1.2pt);
\node[ink] at (300:1.5) {$12$}; \node[sea] at (180:1.45) {$1$};
\node[black!74] at (60:1.6) {Hilbert}; \node[anchor=west] at (0:1.15) {$0$};
\node[ocher] at (240:1.5) {$-J$}; \node at (0,-2.04) {(b) $x\mapsto f_\alpha(\bar x)$};
\end{scope}
\begin{scope}[xshift=6.95cm]
\draw[c12] (0,0)--(1.1,0); \draw[c1] (1.1,0)--(2.2,0);
\draw[ocher,line width=3pt] (2.2,0)--(3.3,0); \draw[c1] (3.3,0)--(4.4,0);
\node at (-.3,0) {$\cdots$}; \node at (4.75,0) {$\cdots$};
\foreach \x/\lbl in {1.1/u,2.2/u+j,3.3/u+2j}{
\draw (\x,-.13)--(\x,.13); \node[below] at (\x,-.13) {$\lbl$};}
\foreach \x/\lbl/\col in {.55/12/ink,1.65/1/sea,2.75/23/ocher,3.85/1/sea}
\node[\col] at (\x,.38) {$\lbl$};
\draw[ocher,decorate,decoration={brace,amplitude=3pt,mirror}] (2.2,-.62)--(3.3,-.62);
\node[ocher] at (2.75,-.92) {$J$};
\node at (2.2,-2.04) {(c) detail near $t=u$ in (a)};
\end{scope}
\end{tikzpicture}
\caption{The two circles at \(\alpha=3/5\), read counterclockwise
from \(t=0\). The numbers identify the cuts used for the trace norm.
Grey indicates the Hilbert norm. In (a) the arc for \(12\)
ends at \(u=1/3\). Panel (c) enlarges the next two intervals
of length \(j=u/60000\). The second is \(J\), assigned to \(23\).
Reflection in (b) reverses the order.}
\label{fig:order}
\end{figure}

\subsection{Why the cyclic arrangement matters}

A Schatten norm at a single cut ignores conjugation. So does a weighted
sum of functions of the individual Schmidt spectra. Our extra choice
is where to place each cut on the boundary of the unit disk.
An analytic function with prescribed boundary modulus acquires a phase.
We first choose the modulus using cut \(12\). The phase it induces
changes the singular values seen on a short arc assigned to \(23\).
Reading the circle in the opposite direction reverses the effect.
Section~\ref{sec:separation} computes it explicitly.

Complex interpolation of families of norms can depend on the
arrangement of three or more boundary values
\cite{CCRSW,CJ,Qiu}. Here we need that dependence together with
multiplicativity, additivity and the bound \eqref{eq:instr}. We give the finite-dimensional argument, including the
multiplication and direct-sum identities needed for spectral points.
Vrana \cite{Vfamily} constructed a family of multipartite measures,
and Bug\'ar and Vrana \cite{BV} interpolated between bipartitions using
operator geometric means. For \(1/2\le\alpha<1\), their
Corollaries~3.25 and 5.5 already give existence of a point on the
full semiring with the prescribed rank formula for arbitrary weights
on states flat on \emph{all} cuts. We construct two explicit extensions,
show agreement under flatness on just the selected cuts, and determine
the sign of their difference on \(M\).

In discussing conversion to a bipartite target, Vrana
\cite[Sec.~6]{Verror} suggests that fixing the order and a convex
combination of cut entropies might determine a unique R\'enyi
generalization. Our three cuts all separate laboratories
\(1\) and \(3\). The spectral axioms and the values
\eqref{eq:flat} alone permit two different answers.
The existence question in Problem~E38 \cite{E38} asks which orders
and weights are possible. Our single-site weight changes below \(1/2\),
so the case of equal weights on just two crossing cuts at low orders
remains outside our result.

Related examples distinguish other conversion tasks. In Houlberg's example \cite{Houlberg}, the obstruction is to tensor
restriction and the approximate LOCC rates are one. Su's preparation
bound \cite[Theorem~1]{Su} also implies a conversion bound in one
direction between two code states equivalent after any merger.
Preparing \(n\) copies of the first state costs \(8n\) for \(q=2\) at the prices of \cite[Fig.~1]{Su}.
Composing with a trace-preserving separable conversion to \(m\)
copies of the second state therefore gives \(F\le2^{(8n-9m)/3}\).
Here the source and target form a conjugate pair, and the test
controls their direct approximate conversion by separable operations.

Section~\ref{sec:disk} constructs the norms and
Section~\ref{sec:filter} treats the low orders. An exact monotone
need not control small errors in exponentially large dimensions.
For this reason Section~\ref{sec:rate} bounds the accepted target
weight directly. All logarithms are natural.

\section{Interpolating ordered cuts}\label{sec:disk}

Each flattening has the same singular values on a tensor and its
conjugate.  We place several flattenings around a circle and ask how
small their norms can be on the boundary of a \emph{single} analytic
function with prescribed value at the center.  Conjugating its Taylor
coefficients reverses the order of the boundary conditions.

Fix $k\ge 2$ labeled parties.  Partition the circle into finitely many
arcs, with $\zeta=e^{2\pi it}$ and normalized measure $dt$ on $[0,1)$.
On each arc fix a nonempty proper subset $S_t$ of the parties and a
number $1\le p_t\le 2$.  Use the same prescription in all finite
dimensions.  For $x\in V=\bigotimes_{i=1}^k\mathbb C^{d_i}$ let
$X_{S_t}$ be its coefficient matrix with rows indexed by $S_t$ and
columns by the complement.  Put
\[
 n_t(x)=\|X_{S_t}\|_{p_t},\qquad
 \|X\|_p=\Big(\sum_j \sigma_j(X)^p\Big)^{1/p},\qquad
 \frac1q=\int_0^1\frac{dt}{p_t},\qquad \alpha=\frac q2 ,
\]
where the $\sigma_j$ are singular values.  At $p=2$ this is the
Hilbert norm for every cut.  We identify complex linear functionals
with their coefficients under the \emph{bilinear} pairing
$g\cdot x=\sum_\nu g_\nu x_\nu$, so that
$\langle x,y\rangle=\bar x\cdot y$.  Thus the dual norm $n_t^\vee$ is the
Schatten norm on the same cut with $1/p_t'=1-1/p_t$, by trace duality
and invariance of singular values under conjugation.  At $p_t=1$ the
dual is the operator norm.

For a boundary function $F$ define
\[
 \|F\|_{n,2}^2=\int_0^1 n_t(F(\zeta))^2\,dt .
\]
Our norm and its polar are
\begin{equation}\label{disk:norm}
 N(x)=\inf_{F(0)=x}\|F\|_{n,2},\qquad
 N^\vee(g)=\sup_{N(x)\le 1}|g\cdot x| ,
\end{equation}
where the infimum is over analytic polynomials with coefficients in $V$.
For the reflected prescription $n_{-t}$ the norm at $x$ is $N(\bar x)$,
as one sees by replacing $F(z)$ by $\overline{F(\bar z)}$.
Rotating all the arcs together leaves $N$ unchanged by precomposition.
For a division into two arcs, reflection agrees with a rotation of the
prescription. Detecting conjugation therefore requires at least three arcs.

\begin{theorem}\label{thm:disk}
For the above cut and exponent data, $f=N^q$ is a spectral point
of order $\alpha=q/2$ on the unnormalized pure-state LOCC semiring
of $k$ labeled parties.  Both $N$ and $N^\vee$ are invariant under
local isometries and multiplicative under tensor products grouping
like parties.  For direct sums with orthogonal blocks at every party,
\[
 N\Big(\bigoplus_i x_i\Big)^q=\sum_i N(x_i)^q .
\]
For any family of product maps $K_j$ with $\sum_j K_j^*K_j\le I$
on the input space,
\begin{equation}\label{disk:branches}
 \sum_j N(K_jx)^2\le N(x)^2 .
\end{equation}
Given the finite dimensions and cuts, the norms and $f$ are computable
to any prescribed absolute error with oracle access to the arc endpoints,
exponents and input coordinates. The arcs are supplied in cyclic order,
with endpoints $0=t_0\le\cdots\le t_s=1$ after a rotation.
\end{theorem}

\subsection{Duality at the center}

The key to multiplication is that optimal analytic functions have
constant boundary norm.  A bound on their mean square alone would
give no such control of their pointwise tensor product.

\begin{lemma}\label{disk:fields}
Let $n_t$ be any measurable family of norms on a finite-dimensional
complex space, uniformly equivalent to a fixed Hilbert norm.  With
\eqref{disk:norm} one has
\[
 N(x)=\min_{F(0)=x}\|F\|_{n,2},\qquad
 N^\vee(g)=\min_{G(0)=g}\|G\|_{n^\vee,2},
\]
where both minima are over the corresponding Hardy spaces $H^2$.
If $N(x)=N^\vee(g)=g\cdot x=1$, then any minimizing pair satisfies
\[
 n_t(F(\zeta))=n_t^\vee(G(\zeta))=G(\zeta)\cdot F(\zeta)=1
 \quad\text{almost everywhere}.
\]
In particular both functions are bounded and analytic on the disk.
\end{lemma}

\begin{proof}
Under either boundary norm the completion of the analytic polynomials
is the subspace of $L^2$ with vanishing negative Fourier coefficients.
We identify these boundary functions with their analytic extensions.
Evaluation at zero is the constant coefficient.  It is continuous and
onto, so $N$ is a quotient norm.  Taylor truncation preserves the
constant coefficient and converges in the boundary norm.  Weak
compactness of bounded closed balls and weak lower semicontinuity
of the norm give the first minimum.

For analytic $F,G$ in $H^2$, polynomial approximation gives
$G\cdot F\in H^1$ and
\[
 \int_0^1 G(\zeta)\cdot F(\zeta)\,dt=G(0)\cdot F(0).
\]
Hence $N^\vee(G(0))\le\|G\|_{n^\vee,2}$.  For the opposite inequality
take any $g$ of polar norm one.  The functional $F\mapsto g\cdot F(0)$
has norm one on the analytic subspace.  Extend it to the whole boundary
space with the same norm by Hahn--Banach.  Coordinatewise $L^2$ duality
represents the extension by integration against $G$ in the bilinear
pairing.

The extension norm equals $\|G\|_{n^\vee,2}$.  Cauchy--Schwarz gives
the upper bound.  For the lower bound, normalize a countable dense
set of nonzero vectors by $n_t$ and choose the first normalized vector
$v(t)$ with
$\operatorname{Re}(G(\zeta)\cdot v(t))\ge
(1-\epsilon)n_t^\vee(G(\zeta))$.
This choice is measurable, since the dual norm is the supremum over
the same list.  Test on $n_t^\vee(G(\zeta))v(t)$ and let
$\epsilon\downarrow0$.  The extension annihilates every $\zeta^j v$
with $j>0$, so $G$ has no negative frequencies.  Testing constants
gives $G(0)=g$.  This proves the second minimum by homogeneity.

For the indicated unit pair, suppressing boundary arguments, we have
\[
 1=\int_0^1\operatorname{Re}(G\cdot F)\,dt
 \le \int_0^1 n_t^\vee(G)n_t(F)\,dt
 \le \|G\|_{n^\vee,2}\|F\|_{n,2}=1 .
\]
Equality forces $G\cdot F=n_t(F)^2=n_t^\vee(G)^2$ almost everywhere.
The scalar function $G\cdot F$ is real on the boundary and has no
negative frequencies, so it is constant with value its mean, one.
Uniform norm equivalence and the Poisson formula now give boundedness
in the disk.
\end{proof}

\subsection{Products and sums}

For the prescribed cuts, $D=\dim V$ gives
\[
 \|x\|_2\le N(x)\le \sqrt D\,\|x\|_2
\]
by evaluation of the constant coefficient and the constant trial.
In either boundary family, local contractions act by left and right
matrix contractions on each flattening, hence decrease every singular
value by the min--max principle.  Apply the contractions to the
minimizers in Lemma~\ref{disk:fields}.  This proves contractivity for
both center norms, including for rectangular maps.  An isometry and
its adjoint thus give invariance under local embeddings and zero padding.

Choose $x,y$ of $N$-norm one and \emph{any} norming functionals $g,h$
of polar norm one with $g\cdot x=h\cdot y=1$.  Tensor their primal
minimizers pointwise and do the same for their dual minimizers.
The products are bounded analytic functions.  Each cut matrix is a
Kronecker product up to row and column permutations, so the two
boundary norms multiply, including the operator norm.  Consequently
\[
 N(x\otimes y)\le 1,\qquad N^\vee(g\otimes h)\le 1,\qquad
 (g\otimes h)\cdot(x\otimes y)=1 .
\]
Both bounds are equalities.  Every dual unit vector attains its norm
at some primal unit vector in finite dimension.  Thus both norms
multiply on all inputs, and products of arbitrary norming functionals
remain norming.  The same argument applies to measurable families
as in Lemma~\ref{disk:fields} whenever both boundary norms multiply
across formats.  In particular the product identities still hold for
measurably varying cuts and Schatten exponents in $[1,\infty]$.

For sums we need scalar factors with prescribed moduli.  For real
$b\in L^\infty$ write
\[
 \mathcal H_b(z)=\int_0^1\frac{\zeta+z}{\zeta-z}\,b(t)\,dt ,
 \qquad |z|<1 .
\]
Its real part is the Poisson extension of $b$.  Thus
$\exp(\mathcal H_b)$ is bounded analytic with bounded inverse,
boundary modulus $e^b$ almost everywhere and value $\exp(\int_0^1 b\,dt)$
at zero.

For the direct sum identity omit zero summands by padding.  If at
least one remains, put
$s=(\sum_i N(x_i)^q)^{1/q}$ and $w_i=(N(x_i)/s)^q$ for the remaining
summands.  Take minimizing pairs $F_i,G_i$ for $x_i/N(x_i)$ and
norming functionals as above.  With $b(t)=1/p_t$, form
\[
 F(z)=\bigoplus_i w_i^{\mathcal H_b(z)} F_i(z),\qquad
 G(z)=\bigoplus_i w_i^{1-\mathcal H_b(z)} G_i(z).
\]
Every cut has nonempty sides, so the blocks have disjoint row and
column spaces.  Their norms are $w_i^{1/p_t}$ on the primal side
and $w_i^{1/p_t'}$ on the dual side.  Both block matrices therefore
have boundary norm one, also when $p_t'=\infty$ and the dual takes the
maximum.  At zero, $F(0)=(\bigoplus_i x_i)/s$ and
$G(0)\cdot F(0)=\sum_i w_i=1$, since $\mathcal H_b(0)=1/q$.
This proves the direct sum identity.  In dimension one $N$ is
absolute value.  Hence $f(\sqrt c\,x)=c^\alpha f(x)$
for $c\ge0$ and $f$ takes value $d$ on the unnormalized diagonal
$\sum_{j=1}^d e_j^{\otimes k}$.

The scalar argument also gives a useful estimate away from zero.
Let $N_a$ denote the center norm after pulling the boundary data back
by a disk automorphism taking $0$ to $a$.  For a bounded analytic
trial $Y$ whose boundary norm is bounded away from zero and $Y(a)\ne0$,
\begin{equation}\label{disk:log}
 \log N_a(Y(a))\le
 \int_0^1 \log n_t(Y(\zeta))\,\frac{1-|a|^2}{|\zeta-a|^2}\,dt .
\end{equation}
Indeed multiply $Y$ by $\exp(-\mathcal H_b)$ with
$b(t)=\log n_t(Y(\zeta))$ and compose with the automorphism.  The
new boundary norm is one.  The same estimate holds for the polar
by Lemma~\ref{disk:fields}.

\subsection{A common bound for product operations}

We now use the restriction $1\le p_t\le 2$.  The estimate for a
classical list of outcomes involves squares, even when $q=1$.
It follows from a bound on each branch with one density matrix
that works for all branches at once.

\begin{lemma}\label{disk:support}
For each nonzero $x$ there is a positive semidefinite matrix $\Omega_x$
of trace one on the input space such that every product map $K$, with
arbitrary finite local output dimensions, satisfies
\[
 N(Kx)^2\le N(x)^2\operatorname{tr}(\Omega_x K^*K).
\]
\end{lemma}

\begin{proof}
First fix one cut and a matrix $X$ with $\|X\|_p=1$, $1\le p\le2$.
Group the local factors of $K$ as $A\otimes B$, so the output matrix
is $AXB^{\mathsf T}$.  We seek an input density $W_X$ bounding
$\|AXB^{\mathsf T}\|_p^2$ by $\operatorname{tr}(W_XK^*K)$.
Write $X=U\Sigma V_0^*$ on its positive singular support and set
\[
 X(z)=U\Sigma^{p(1+z)/2}V_0^*,\qquad \theta=2/p-1 .
\]
Then $X(\theta)=X$.  On the line $\operatorname{Re}z=0$ the coefficient
vector $v_s$ of $X(is)$ has Hilbert norm one, and
\[
 \|AX(is)B^{\mathsf T}\|_2^2
   =\operatorname{tr}(v_sv_s^*K^*K).
\]
On the line $\operatorname{Re}z=1$, split the power of $\Sigma$ into
two factors $\Sigma^{p/2}$ with the unitary $\Sigma^{ips/2}$ between
them.  The trace norm of a product is at most the product of the two
Hilbert--Schmidt norms, whence
\begin{align*}
 \|AX(1+is)B^{\mathsf T}\|_1^2
 &\le \|AU\Sigma^{p/2}\|_2^2
           \|\Sigma^{p/2}V_0^* B^{\mathsf T}\|_2^2\\
 &=\operatorname{tr}(W_1K^*K),\\
 W_1&=(U\Sigma^pU^*)\otimes
          (\overline{V_0}\Sigma^p V_0^{\mathsf T}).
\end{align*}
Both factors of $W_1$ have trace one.  At $p=2$ or $p=1$ use the
corresponding boundary density at $s=0$.

For $1<p<2$, let $\mu_\theta$ be harmonic measure on the two boundary
lines of the strip viewed from $\theta$.  Define $W_X$ by averaging
$v_sv_s^*$ on the left line and $W_1$ on the right against this
probability measure.  To verify the bound, suppose the output
$Y=AXB^{\mathsf T}$ is nonzero and write $Y=P T Q^*$ on its positive
singular support.  The bounded analytic function
\[
 \operatorname{tr}\!\left[
 Q(T/\|T\|_p)^{p(1-z)/2} P^* A X(z) B^{\mathsf T}\right]
\]
equals $\|Y\|_p$ at $\theta$, since $p(1-\theta)/2=p-1$.
The factor preceding $A$ has Hilbert--Schmidt norm one on the left
and operator norm one on the right.  Trace duality bounds the squared
modulus on the two lines by the corresponding traces above.  Mapping
the strip to the disk and applying the submean inequality to the
squared modulus gives
\[
 \|Y\|_p^2\le\operatorname{tr}(W_X K^*K).
\]
Only the scalar test used $Y$, so $W_X$ is independent of $A,B$.

Finally normalize $N(x)=1$ and use a minimizing $F$ from
Lemma~\ref{disk:fields}.  Almost everywhere the prescribed cut matrix
of $F(\zeta)$ has Schatten $p_t$-norm one.  Let $\Omega_x$ be the
integral of the corresponding $W_X$, restoring the original order
of factors.  These matrices are measurable by spectral calculus on
each rank stratum, since the formulas are unchanged by the choice of
singular bases.  Using $KF$ as a trial for $Kx$ and integrating the
one-cut estimate proves the assertion after rescaling.
\end{proof}

Summing Lemma~\ref{disk:support} proves \eqref{disk:branches}, with
monotone convergence for a countable list.  Equivalently,
\[
 \left(\sum_j f(K_jx)^{1/\alpha}\right)^\alpha\le f(x).
\]
This is \eqref{eq:instr}, which gives monotonicity for pure outputs
of separable operations.  In particular the two complementary
projections at any one party satisfy the Jensen--Vrana criterion
\cite[Theorem~3.1]{JV}.

\subsection{Two-sided evaluation}\label{disk:evaluation}

It remains to justify the computability assertion of
Theorem~\ref{thm:disk}.  Lemma~\ref{disk:fields} and polynomial density
give
\[
 N(x)=\sup_{G\ne0}\frac{|G(0)\cdot x|}{\|G\|_{n^\vee,2}}
\]
over analytic polynomials.  Enumerate nonzero polynomials $G$ with
rational complex coefficients for this lower bound.  For upper bounds
use \eqref{disk:norm} with constant term $x$ and rational complex
coefficients of positive degree.  Density gives convergence on both
sides.  Interchanging the two boundary families evaluates $N^\vee$.

For each polynomial the integral is computable.  Approximate the
matrix by one with rational complex entries, isolate the eigenvalues
of its Gram matrix and take square roots. One may first factor
the characteristic polynomial into square-free parts to retain
multiplicities.  The operator norm of the
matrix perturbation bounds the error in each singular value.
Changing a reciprocal exponent by at most
$\delta$ changes the norm by a factor at most $D^\delta$, by the
finite-dimensional comparison of $\ell^p$ norms.  Thus rational
approximations to $1-1/p_t$ suffice even without deciding whether
it vanishes.  Rescale each arc to $[0,1]$, multiplying by its length,
which also covers zero lengths.  For a polynomial $\sum_m a_m z^m$,
the sums $\sum_m\|a_m\|_2$ and $2\pi\sum_m m\|a_m\|_2$ bound its
size and derivative in $t$.  Since both boundary norms on each arc
are $\sqrt D$-Lipschitz in Hilbert norm, these bounds control the
quadrature error for their squares.

At stage $l$ refine the first $l$ tests on each side to absolute
error at most $2^{-l}$, retaining outward bounds and zero as a lower
bound.  For a nonzero trial $G(z)=\sum_m g_m z^m$, norm comparison and
Parseval give $\|G\|_{n^\vee,2}^2\ge D^{-1}\sum_m\|g_m\|_2^2>0$.  The interval eventually
has width below any requested positive tolerance, even for $x=0$.
Raising a nonnegative value to $q\in[1,2]$ is likewise computable.
The procedure gives no bound on computational efficiency.

\section{Two cuts detect a phase}\label{sec:separation}

We now construct the point in Theorem~\ref{thm:main} for
\(1/2\le\alpha<1\). Set
\[
 u=\frac{1-\alpha}{2\alpha},\qquad j=\frac{u}{60000},
 \quad I=(0,u),\quad J=(u+j,u+2j),\quad
 T=(u,u+j)\cup(u+2j,2u).
\]
In particular \(0<u\le1/2\). Use the trace norm on cuts \(12,23,1\)
along \(I,J,T\), respectively, and the Hilbert norm elsewhere.
Figure~\ref{fig:order} shows the placement of the short arc \(J\).
The total length of the trace arcs is \(2u\), so the direct-sum
exponent in Theorem~\ref{thm:disk} is \(2/(1+2u)=2\alpha\).
Write \(N\) for this disk norm and put \(f_\alpha=N^{2\alpha}\).

\subsection{A trial function for each orientation}

Take a Schmidt expansion \(M=\sum_{\nu=0}^3\sqrt{\lambda_\nu}\,U_\nu\)
on cut \(12\), retaining the phases in the unit product vectors \(U_\nu\).
The two factors of \(U_0\) are singlets up to phase. Indeed
\(U_0=i(C_2-C_3)/2\), and subtracting \(U_0/\sqrt2\) from
\eqref{eq:M} leaves \((C_1-(C_2+C_3)/2)/\sqrt6\), with three equal
singular values \(1/\sqrt6\). Thus \(\lambda_0=1/2\) and
\(\lambda_1=\lambda_2=\lambda_3=1/6\).
Put
\[
 H=\mathcal H_{\mathbf1_I},\qquad
 Z=\sum_{\nu=0}^3\lambda_\nu^{1/(1+u)},\qquad
 r_\nu=\lambda_\nu^{1/(1+u)}/Z,\qquad L_0=Z^{(1+u)/2}.
\]
Off \(I\) we want both fields to have Schmidt amplitudes of modulus
\(\sqrt{r_\nu}\). On \(I\) we want the first field to have trace norm
one and every singular value of the second to be one. Since
\(\operatorname{Re}H=\mathbf1_I\) almost everywhere on the boundary, take
\begin{equation}\label{eq:trials}
 X(z)=\sum_\nu r_\nu^{(1+H(z))/2}U_\nu,\qquad
 Y(z)=\sum_\nu r_\nu^{(1-H(z))/2}U_\nu .
\end{equation}
The same \(U_\nu\) occurs in both fields. Since \(H(0)=u\), we have
\(X(0)=M/L_0\) and \(Y(0)\cdot\bar M=L_0\).
Thus \(X\) gives an upper bound for \(N(M)\), while the \emph{bilinear}
pairing with \(Y\) gives a lower bound for \(N(\bar M)\).

On \(I\) the singular values of \(X\) have moduli \(r_\nu\), and those
of \(Y\) are all one. The trace and dual operator norms are therefore
one. Off \(I\), both fields have Hilbert norm one. On \(T\), their
norms in the prescribed primal and dual spaces are \(\sqrt2\) and
\(1/\sqrt2\). Indeed, the three equal weights \(r_1,r_2,r_3\)
make the last three terms in each field proportional to \(M-U_0/\sqrt2\).
Thus each complementary pair of basis words has equal
amplitudes within the pair, and no two words in the support differ at
one site. The single-qubit marginal is consequently \(I_2/2\).
The two factors from \(T\) cancel in the comparison. It remains to
compute what happens on \(J\).

\subsection{Changing the flattening}

Collins \cite{Collins} used the same state, up to phase, in studying
simultaneous typicality. Li \cite[Remark~3.2(b) and Lemma~3.5]{Li}
computed the sine dependence below at singlet weight \(1/2\) for a
two-marginal smoothing problem. Here the weight varies with the order.
We need a comparison between two analytic fields, since an accepted
output need not satisfy the marginal bounds used in smoothing.

Write \(t=u+s\) with \(j<s<2j\). Integrating the imaginary part of
the kernel in \(H\) gives
\[
 \operatorname{Im}H(e^{2\pi it})
 =\int_0^u\cot(\pi(t-v))\,dv
 =\frac1\pi\log\frac{\sin(\pi(u+s))}{\sin(\pi s)} .
\]
The singlet probability in each field is
\(h=r_0=1/(1+3^{u/(1+u)})\). Relative to the other three terms the
singlet acquires phases \(+\phi\) and \(-\phi\), respectively, with
\[
 \phi=\frac{\log 3}{2\pi(1+u)}
       \log\frac{\sin(\pi(u+s))}{\sin(\pi s)} .
\]
Up to an overall phase, the coefficients of \(C_1,C_2,C_3\)
in \(\sqrt6\,X,\sqrt6\,Y\) are
\[
 b,\quad -b/2+i d e^{\pm i\phi},\quad -b/2-i d e^{\pm i\phi},
 \qquad b=\sqrt{2(1-h)},\quad d=\sqrt{6h}/2 .
\]
For coefficients \(a_1,a_2,a_3\) summing to zero the \(23\)
flattening, before division by \(\sqrt6\), is
\[
 \begin{pmatrix}
 0&0&0&a_3\\
 0&a_1&a_2&0\\
 0&a_2&a_1&0\\
 a_3&0&0&0
 \end{pmatrix}
\]
up to row or column permutations. The middle block has singular
values \(|a_1-a_2|\) and \(|a_1+a_2|=|a_3|\).
After division the squared singular values for the two fields are
\begin{equation}\label{eq:singlet}
 P_\pm=\frac{3-2h}4\pm\frac{\sqrt3}2\sqrt{h(1-h)}\sin\phi,
 \qquad (1-P_\pm)/3\quad\text{with multiplicity three}.
\end{equation}
The change of cut has converted the relative phase into a difference
of singular values.

For \(0\le v\le1\), the sine of \(\pi v\) lies between \(2\min(v,1-v)\)
and \(\pi\min(v,1-v)\). Since
\(u-s\le\min(u+s,1-u-s)\le u+s\), the ratio in the logarithm lies
between \(59998/\pi\) and \(60001\pi/2\).
Since \(1+u\le3/2\), we have \(1.14<\phi<2.01\)
and \(1/(1+3^{1/3})\le h<1/2\).
For instance \(9.85<\log(59998/\pi)\),
\(\log(60001\pi/2)<11.46\), and \(1.0986<\log3<1.0987\).
Both \(\phi\) and \(\pi-\phi\) exceed \(1\), so
\(\sin\phi\ge\sin1\ge1-1/6>0.75\).
The oscillating term in \eqref{eq:singlet} has magnitude greater than
\(\sqrt3(0.48)(0.75)/2>0.31\), giving
\(P_+>0.81\) and \(P_-<0.26\).
Since \(\max\{P_-,(1-P_-)/3\}\le1/3\), on \(J\) we have
\[
 n_t(X)\le \kappa_+=0.9+\sqrt{0.57},\quad
 n_t^\vee(Y)\le \kappa_-=1/\sqrt3,\quad \kappa_+\kappa_-<24/25 .
\]
Here \(s\mapsto\sqrt{s}+\sqrt{3(1-s)}\) decreases for \(s>1/4\).

Multiply the fields by scalar outer functions with boundary moduli
\(\kappa_+^{-1},\kappa_-^{-1}\) on \(J\), \(2^{-1/2},2^{1/2}\) on \(T\), and one
elsewhere. Their values at zero are the geometric means of these
moduli. The resulting tests with boundary norms at most one give
\[
 N(M)\le L_0 \kappa_+^j 2^{|T|/2},\qquad
 N(\bar M)\ge L_0 \kappa_-^{-j}2^{|T|/2}.
\]
Raising their ratio to \(2\alpha\) proves \eqref{eq:gap} in this range
because \(2\alpha j=(1-\alpha)/60000\).

\subsection{What the flat states see}\label{sec:highflat}
For \(x\) flat on the three chosen cuts, let \(w\) be a scalar outer
function with modulus \(\sqrt{D_b(x)}\) on the trace arc of cut \(b\)
and one elsewhere, with \(w(0)>0\). The fields \(x/w\) and \(w\bar x\)
have primal and dual boundary norm one and pair to one at zero. In
particular
\[
 N(x)=w(0)=\prod_b D_b(x)^{\ell_b/2},
 \qquad N(y)\ge N(x)|\langle x,y\rangle|,
\]
where \((\ell_{12},\ell_{23},\ell_1)=2u\theta\). This proves
\eqref{eq:flat} for \(\alpha\ge1/2\). Conjugating all coefficients in
an analytic trial function reflects the boundary prescription. Thus
reversing its order gives the point \(x\mapsto f_\alpha(\bar x)\).

\section{Lowering the spectral order by filtering one site}\label{sec:filter}

Yan and Gan \cite[Appendix~B]{YG} use products of Schatten costs on
trees, with a balance condition on the densities at an optimal
factorization. The edge cuts of a tree cannot cross. Our remaining
factor is a disk norm on crossing cuts. It need not be differentiable,
and we will need one estimate valid for all product Kraus operators.

The disk norms of Theorem~\ref{thm:disk} have direct sum exponent $q\geq1$.
To reach a smaller exponent $p$, we factor the input at one site and
measure the two factors at different exponents. Scalar H\"older gives
the desired exponent for block diagonal factorizations. The main issue
is to show that mixing the blocks cannot improve the infimum. The same
optimality test will handle joint filters on tensor products.

Fix the first site $\mathcal A$ of a tensor with $k\geq 2$ labeled sites.
We write $gx$ for the action of $g$ on this site alone, and use
$\|g\|_r=(\operatorname{tr}|g|^r)^{1/r}$ for all $r>0$, including $r<1$.
Let $N$ be the disk norm and let $\alpha$ now denote the order after
filtering. Put
\begin{equation}\label{filter:def}
  0<p=2\alpha<q,\qquad \frac1r=\frac1p-\frac1q,\qquad
  L(x)=\inf_{g\in\mathrm{GL}(\mathcal A)}\|g\|_r N(g^{-1}x),\qquad
  f(x)=L(x)^p .
\end{equation}

\begin{theorem}\label{thm:filter}
For the finite arc data of Theorem~\ref{thm:disk}, let
$q^{-1}=\int_0^1 p_t^{-1}\,dt$. For $0<2\alpha<q$ the function
$f$ in \eqref{filter:def} is a spectral point of order $\alpha$
on $k$ labeled parties in all finite dimensions. For each $x\ne0$
there is a density matrix
$\Omega_x^{L}$ on the input space such that every rectangular
product map $K$ satisfies
\begin{equation}\label{filter:support}
 L(Kx)^2\le L(x)^2\operatorname{tr}(\Omega_x^{L} K^*K).
\end{equation}
Consequently, for any family of product Kraus operators satisfying
$\sum_j K_j^*K_j\le I$,
\begin{equation}\label{filter:instrument}
 \sum_j L(K_j x)^2\le L(x)^2 .
\end{equation}
The value is computable to arbitrary absolute accuracy given
approximations to the arc endpoints, $1/p_t$, $p$ and $x$, with the cuts
specified.
\end{theorem}

\subsection{Support and optimality}
Let $X$ be the flattening of $x\ne0$ with rows indexed by $\mathcal A$ and
write $\mathcal A_0=\operatorname{ran} X$. The infimum is unchanged if we
replace $\mathcal A$ by $\mathcal A_0$. Indeed, for $x=gu$ and the orthogonal projection
$P\colon \mathcal A\to \mathcal A_0$, the surjection $Pg$ has a polar decomposition
$Pg=bV$ with $b>0$ on $\mathcal A_0$ and $VV^*=I_{\mathcal A_0}$. Then $x=b(Vu)$
on the smaller space, $\|b\|_r\le\|g\|_r$ by singular value
monotonicity, and $N(Vu)\le N(u)$. Conversely, extend $b$ by
$\epsilon I$ on $\mathcal A_0^\perp$ and let $\epsilon$ decrease to zero.
This also proves invariance under local isometries at $\mathcal A$, and at
every other site it follows from the same invariance for $N$.

Right multiplication of $g$ by a unitary and rescaling $g$ leave the
cost unchanged. Thus we may take $g>0$ and $\|g\|_r=1$. On $\mathcal A_0$
the infimum is attained, since
\[
 N(g^{-1}x)\ge \|g^{-1}X\|_2\ge
 \frac{\sigma_{\min}(X)}{\sigma_{\min}(g)}
\]
keeps the least singular value of $g$ away from zero on each bounded
sublevel set. Here $\|\cdot\|_2$ is the Hilbert--Schmidt norm and
$X$ has full row rank on $\mathcal A_0$. In the original space of dimension
$d=\dim \mathcal A$, local contraction for $N$ and the trial $g=I$ give
\begin{equation}\label{filter:bounds}
 N(x)\le L(x)\le d^{1/r}N(x).
\end{equation}

For $u\ne0$ let $\mathcal E(u)$ be the set of complex linear
functionals $\ell$ with $N^\vee(\ell)\le1$ and $\ell(u)=N(u)$.
Associate to $\ell\in\mathcal E(u)$ the matrix $D_\ell$ on the
first site determined by
\[
 \operatorname{tr}(D_\ell H)=\frac{\ell(Hu)}{N(u)}.
\]
For Hermitian $H$ the right side is real, by differentiating
$\operatorname{Re}\ell(e^{itH}u)$ at its maximum $t=0$.
For $0\le H\le I$ it is nonnegative by contraction of $I-H$.
Taking $H=I$ shows that $D_\ell$ is a density matrix.

\begin{lemma}\label{filter:optimal}
For $x\ne0$ and an invertible $g$, put $u=g^{-1}x$. Then $g$
minimizes \eqref{filter:def} if and only if some
$\ell\in\mathcal E(u)$ satisfies
\begin{equation}\label{filter:stationary}
 D_\ell=D_g,\qquad D_g=\frac{|g|^r}{\operatorname{tr}|g|^r}.
\end{equation}
\end{lemma}

\begin{proof}
Along $g e^{tH}$ with $H$ Hermitian the logarithm of the cost is convex.
For $\log N(e^{-tH}u)$ apply the three-lines theorem to scalar dual
evaluations, using unitarity on imaginary displacements, and take
the supremum over the dual unit ball. For the other term let
$S_j(t)$ be the sum of the first $j$ log singular values of
$g e^{tH}$ in decreasing order. Each $S_j$ is convex by the same
argument applied to the operator norm of the $j$th exterior power.
For decreasing probability vectors $a=(a_1,\ldots,a_d)$ set
$a_{d+1}=0$. Then
\[
 \log\|g e^{tH}\|_r=
 \max_a\left\{
 \sum_{j=1}^d(a_j-a_{j+1})S_j(t)
 -\frac1r\sum_{j=1}^d a_j\log a_j\right\}.
\]
Indeed, summation by parts gives the weighted mean of the log singular
values in the first sum. Jensen's inequality gives the maximum at
weights proportional to the $r$th powers of the singular values.
This proves convexity even for $r<1$.

The right derivative of the log cost at zero is
\begin{equation}\label{filter:direction}
 \Delta_g(H)=\operatorname{tr}(D_g H)-
 \min_{\ell\in\mathcal E(u)}\operatorname{tr}(D_\ell H).
\end{equation}
For the first term differentiate the trace of
$(e^{tH}g^*g e^{tH})^{r/2}$ and use cyclicity. For the second,
$N(e^{-tH}u)$ is the maximum of the real parts of the dual
evaluations. Each maximizer at zero gives a lower bound on the
right derivative. Conversely, take a converging subsequence of
maximizers as $t\downarrow0$. Its limit maximizes at zero and the
first-order expansion is uniform on the compact dual ball.
The minus sign in \eqref{filter:direction} comes from $-Hu$.

Every competitor has the form $g e^H U$ with $U$ unitary, by polar
decomposition. Thus optimality is equivalent to
$\Delta_g(H)\ge0$ for every Hermitian $H$. The image of
$\mathcal E(u)$ under $\ell\mapsto D_\ell$ is compact and convex,
so separation in the real space of Hermitian matrices gives
\eqref{filter:stationary}.
\end{proof}

\subsection{Products and sums}
Choose optimal filters $g,h$ for two nonzero inputs $x,y$ on their
respective supports, with witnesses $\ell,m$ from
Lemma~\ref{filter:optimal}. Multiplicativity of $N$ and $N^\vee$
makes $\ell\otimes m$ norming for the product of the residual
tensors. Testing on product matrices, which span the full matrix
space, gives
\[
 D_{\ell\otimes m}=D_\ell\otimes D_m=D_g\otimes D_h=D_{g\otimes h}.
\]
The first-site support of the product is the product of the supports.
The lemma therefore proves optimality against every joint filter.
The cost at $g\otimes h$ is $L(x)L(y)$.

For $x=x_1\oplus x_2$ with nonzero blocks, the first-site support is
the direct sum of the two supports since the other sites also have
disjoint blocks. For block diagonal filters the cost is
\[
 \left(\sum_i\|g_i\|_r^r\right)^{1/r}
 \left(\sum_i N(g_i^{-1}x_i)^q\right)^{1/q}
 \ge \left(\sum_i L(x_i)^p\right)^{1/p}
\]
by H\"older with exponents $r/p,q/p$. Scale optimal filters so that
$\|g_i\|_r^r=N(g_i^{-1}x_i)^q=L(x_i)^p$, attaining equality.
At this block diagonal $g$ let $J=I\oplus(-I)$ on the first site.
The same sign change on a second site compensates $J$ on $x$.
Since $gJ=Jg$, this gives $\Delta_g(JHJ)=\Delta_g(H)$.
Formula~\eqref{filter:direction} is convex in $H$, so
\[
 \Delta_g(H)\ge \Delta_g\bigl((H+JHJ)/2\bigr)\ge0 .
\]
The last direction is block diagonal. This proves the unrestricted
minimum and hence additivity of $f$. Zero summands amount to padding.
The unit and the scaling $f(\sqrt c\,x)=c^\alpha f(x)$ for $c\ge0$
follow from \eqref{filter:def}.

\subsection{A common bound for all product maps}
To transfer the supporting density of $N$ to $L$, we must absorb the
action of a Kraus operator on the filtered site. The next estimate
does this with a linear map on the input effects $A^*A$.
For $g=\rho^{1/r}$ we seek a factorization
$Ag=(AgC^{-1/2})C^{1/2}$. The first factor should have Schatten
$r$-size at most one. To sum the estimates over the different
operators $A$, we want $C$ to depend linearly on $A^*A$ up to
a small regularization. Complete positivity will let us apply the
map to one factor of a possibly entangled supporting density.

\begin{lemma}\label{filter:cp}
For $r>0$ and a positive definite density matrix $\rho$ there is a
unital completely positive map $\mathcal C_\rho$ on matrices of the
same size such that, for every rectangular $A$ on this input and
$\epsilon>0$,
\begin{equation}\label{filter:factor}
 \bigl\|A\rho^{1/r}
   \bigl(\mathcal C_\rho(A^*A)+\epsilon I\bigr)^{-1/2}\bigr\|_r
 \le 1.
\end{equation}
\end{lemma}

\begin{proof}
Write $Z=A^*A$. For $0<r\le2$ take
$\mathcal C_\rho(Z)=\operatorname{tr}(\rho Z)I$.
In an eigenbasis of $\rho$, concavity of $s^{r/2}$ first on
diagonal entries and then with weights $\rho_i$ gives
\[
 \operatorname{tr}\bigl((\rho^{1/r}Z\rho^{1/r})^{r/2}\bigr)
 \le \sum_i\rho_i Z_{ii}^{r/2}
 \le \bigl(\operatorname{tr}(\rho Z)\bigr)^{r/2}.
\]

For $r>2$ put $\eta=2/r$. In the strip $0<\operatorname{Re} z<1$
define $\mathcal C_\rho(Z)$ to be the harmonic average at $\eta$
of the boundary values
\[
 C_Z(it)=\rho^{-it/2}Z\rho^{it/2},\qquad
 C_Z(1+it)=\operatorname{tr}(\rho Z)I.
\]
Each prescription is unital and completely positive, hence so is
the average. We factor the boundary matrix $D=C_Z+\epsilon I$ as
$H^*H$ with $H,H^{-1}$ bounded analytic. This permits interpolation
of $A\rho^{z/2}H(z)^{-1}$.

We give the matrix spectral factorization argument for bounded,
uniformly positive data. For the general theorem with the factors
in the opposite order see \cite{EJL}. Transfer the strip to the disk, sending
$\eta$ to zero. There $\epsilon I\le D\le cI$ almost everywhere
for some finite $c$. Minimize
$\int\operatorname{tr}(F^* D F)\,dt$ over matrix functions in $H^2$
with $F(0)=I$. Orthogonal projection in this equivalent Hilbert
norm gives a minimizer. Variations by positive powers of $z$ times
arbitrary matrices give $\int\bar z^j DF\,dt=0$ for $j\ge1$ by
testing real and imaginary variations. Thus $G=(DF)^*$ belongs to $H^2$.
The product $GF$ is in $H^1$ and has Hermitian boundary values $F^*DF$.
Consequently its positive Fourier coefficients also vanish. It is constant, say
$X_0$, with
\[
 X_0\ge\epsilon\int F^*F\,dt\ge\epsilon I.
\]
The boundary identity bounds $F$ and hence $G$. Both functions are
bounded analytic and $GF=X_0$ throughout the disk. Consequently
$H=X_0^{-1/2}G$ has inverse $F X_0^{-1/2}$. On the boundary
$HF=X_0^{1/2}$ and $F^* D F=X_0$ give $H^*H=D$.

Back on the strip put $Y(z)=A\rho^{z/2}H(z)^{-1}$. On the left
boundary $Y^*Y\le I$ by the choice of $C_Z(it)$. On the right
$H^*H$ is scalar and $\|A\rho^{(1+it)/2}\|_2^2=
\operatorname{tr}(\rho Z)$, so $\|Y\|_2\le1$ there.
For a nonzero $Y(\eta)=U S V^*$ take only positive singular
values. The bounded analytic function
\[
 \operatorname{tr}\!\left[
 V(S/\|S\|_r)^{r(1-z/2)} U^*Y(z)\right]
\]
has modulus at most one almost everywhere on the boundary.
Indeed the testing matrix has trace norm one on the left and
Hilbert--Schmidt norm one on the right. The value at $\eta$ is
$\|Y(\eta)\|_r$, proving $\|Y(\eta)\|_r\le1$, also true when
$Y(\eta)=0$. Subharmonicity of $\|H(z)v\|_2^2$ for each vector $v$
gives
\[
 H(\eta)^*H(\eta)\le C,\qquad C=\mathcal C_\rho(Z)+\epsilon I .
\]
Right multiplication of $Y(\eta)$ by the contraction
$H(\eta)C^{-1/2}$ proves \eqref{filter:factor}.
\end{proof}

For any rectangular first-site matrix $b$,
\begin{equation}\label{filter:rect}
 L(bv)\le\|b\|_r N(v).
\end{equation}
Indeed, take the output filter $(bb^*)^{1/2}+\delta I$. Its inverse
times $b$ is a contraction, and we may let $\delta\downarrow0$.

Now write $x=gu$ with $g>0$, $\|g\|_r=1$, and put $\rho=g^r$.
For a product map $K=A\otimes B$, where $B$ is the product on
the remaining sites, let $C=\mathcal C_\rho(A^*A)+\epsilon I$.
Use \eqref{filter:rect} with $b=AgC^{-1/2}$, then
Lemma~\ref{filter:cp} and the supporting density $\Omega_u$ of
Lemma~\ref{disk:support}. This gives
\[
 \begin{aligned}
 L(Kx)^2
 &\le N\bigl((C^{1/2}\otimes B)u\bigr)^2\\
 &\le N(u)^2\operatorname{tr}\bigl(\Omega_u(C\otimes B^*B)\bigr).
 \end{aligned}
\]
Let $\epsilon\downarrow0$. The resulting density on the input is
$(\mathcal C_\rho^*\otimes\mathrm{id})(\Omega_u)$, where the star
denotes the trace adjoint. Complete positivity ensures positivity
even for entangled $\Omega_u$, and unitality preserves its trace
under the adjoint. Along a minimizing sequence for $x$, extract a
convergent subsequence of these densities. At each stage the same
density works for every $K$, so the limit proves
\eqref{filter:support} simultaneously for all $K$, even if $x$
has deficient first-site rank.

Summing gives \eqref{filter:instrument}, also for countable families
by monotone convergence. Since $f^{1/\alpha}=L^2$, this is
\eqref{eq:instr}. It gives monotonicity for exact pure outputs,
including trace loss, and implies the two-projection criterion
of Jensen and Vrana~\cite[Theorem~3.1]{JV}.

\subsection{Evaluation without a rank test}
For $0<t<1$ restrict the filters to a compact set by taking
\[
 L_t(x)=\min_{0\le b\le I}
       \|b+t^2I\|_r\,N\bigl((b+t^2I)^{-1}x\bigr).
\]
Then
\begin{equation}\label{filter:compact}
 L(x)\le L_t(x)\le (1+t)(1+d t^r)^{1/r}L(x).
\end{equation}
Indeed, any positive normalized trial $g$ satisfies $g\le I$.
Taking $b=g$ acts on the original residual by the contraction
$(g+t^2I)^{-1}g$. For each eigenvalue $\lambda$ of $g$ use
$\lambda+t^2\le(1+t)\max\{\lambda,t\}$ and sum the $r$th powers.

Each compact minimum is computable by finite nets. Use a rational Hermitian grid and clip its eigenvalues to $[0,1]$.
This is metric projection in Hilbert--Schmidt norm, so distances
do not increase. The resulting matrices need only be computable.
For example, approximate the scalar clipping function uniformly
on the bounded spectral interval by Bernstein polynomials and apply
them to each grid matrix.
The inverse has operator norm at most $t^{-2}$ and Lipschitz
constant at most $t^{-4}$. Moving $b$ by operator norm $\delta$
changes the Schatten factor by a ratio at most $1+\delta/t^2$ in
either direction, by the eigenvalue perturbation bound. Together
with $\|b+t^2 I\|_r\le d^{1/r}(1+t^2)$ and the finite-dimensional
bound on $N$ from the constant disk trial, these estimates give
an effective mesh. Refine the input enclosures until $0<p<q$ is
certified. An error $\eta$ in $1/r=1/p-1/q$ changes the Schatten
factor by at most a factor $d^\eta$ in either direction, by the
power-mean inequality. Apply Theorem~\ref{thm:disk} at the grid points
and refine the mesh as $t\downarrow0$. The enclosure
\eqref{filter:compact} gives termination to any prescribed absolute
accuracy, including at zero. This completes the proof of
Theorem~\ref{thm:filter}.

\subsection{Scalar filters and the conjugate pair}
Suppose the first-site components of the product unitaries preserving
the line $\mathbb C x$ act irreducibly on $\mathcal A_0$, of dimension $d_0$.
At $g=I$ on that support, $\Delta_I$ is invariant under their
conjugations. Averaging $H$ over this compact group gives
$(\operatorname{tr} H) I/d_0$ by irreducibility. Convexity of
$\Delta_I$ and its vanishing on scalar directions give
$\Delta_I(H)\ge0$. Hence $L(x)=d_0^{1/r}N(x)$.

For $M$ and $\bar M$, simultaneous bit flips preserve the
complementary pairs and simultaneous sign flips preserve all
weight-two words. The qubit bit and sign flips have no common
invariant line. Thus
\begin{equation}\label{filter:pair}
 L(M)=2^{1/r}N(M),\qquad L(\bar M)=2^{1/r}N(\bar M).
\end{equation}
For $0<\alpha<1/2$ take the disk of Section~\ref{sec:separation}
at order $1/2$, so $q=1$ and $r=2\alpha/(1-2\alpha)$.
Set $f_\alpha=L^{2\alpha}$. At this endpoint $j=1/120000$, so
\[
 \frac{f_\alpha(M)}{f_\alpha(\bar M)}=
 \left(\frac{N(M)}{N(\bar M)}\right)^{2\alpha}
 < (24/25)^{\alpha/60000}.
\]
This proves \eqref{eq:gap} in the remaining range.
Conjugation preserves singular values of filters and sends the set
of invertible filters onto itself. Thus reversing the arc order
still gives the point $x\mapsto f_\alpha(\bar x)$.

The filtered and unfiltered prescriptions can also be evaluated
uniformly at the junction. Write $N_\beta$ for the disk at
$\beta=\max\{\alpha,1/2\}$ in Section~\ref{sec:separation}.
By \eqref{filter:bounds},
\[
 N_\beta(x)^{2\alpha}\le f_\alpha(x)
 \le d^{\max\{1-2\alpha,0\}}N_\beta(x)^{2\alpha}.
\]
Refine this enclosure while testing $\alpha<1/2$. If the strict
inequality is certified, switch to \eqref{filter:compact}. Otherwise
the enclosure converges to the value without any equality test.
At the other end, for fixed $x\ne0$ use
$\|g\|_r\ge d_0^{1/r}\sigma_{\min}(g)$ on the support. The
least singular value estimate above gives
$d_0^{1/r}\sigma_{\min}(X)\le L(x)\le d_0^{1/r}N_{1/2}(x)$ on
$\mathcal A_0$. Since $2\alpha/r=1-2\alpha$, the limit of $f_\alpha(x)$
as $\alpha\downarrow0$ is the first-site rank.

\subsection{The weight of the singleton cut}
To finish Theorem~\ref{thm:main}, take $0<\alpha<1/2$ and a unit
vector $x$ flat on the three chosen cuts. Write $D_b=D_b(x)$.
The first-site marginal on its support is $I/D_1$.
Apply the dual bound of Section~\ref{sec:highflat} at order $1/2$
to $y=g^{-1}x$ with $g>0$ on this support. It gives
\[
 \|g\|_r N_{1/2}(g^{-1}x)
 \ge N_{1/2}(x)\|g\|_r\frac{\operatorname{tr}(g^{-1})}{D_1}
 \ge N_{1/2}(x)D_1^{1/r}.
\]
The last step applies the arithmetic--geometric mean inequality
separately to the eigenvalues of $g^r$ and $g^{-1}$. Equality holds
for $g=I$. The trace arc lengths at order $1/2$ are $\theta_b$,
so raising to $2\alpha$ gives
\begin{equation}\label{filter:calibration}
 f_\alpha(x)=D_1^{1-2\alpha}\prod_b D_b^{\alpha\theta_b}
            =\prod_b D_b^{(1-\alpha)\theta_b(\alpha)} .
\end{equation}
The same formula holds for $\bar x$. This gives the singleton
weight in \eqref{eq:flat}.

\section{Exponential decay of the target weight}\label{sec:rate}

To bound the fidelity of an approximate conversion we estimate the
overlap on all accepted branches at once. The input ket is \(M\) and
the target bra is \((\bar M)^*=M^T\) per copy. Thus we can interpolate
the input and the target functional using the \emph{same} tensor \(M\)
at the evaluation point. The two interpolating polynomials will have
different boundary costs.

\subsection{An estimate for the accepted branches}
In this section and Appendix~\ref{sec:certificate} we measure angles
in radians, writing \(z=e^{it}\), \(-\pi<t<\pi\), in place of the
parametrization \(e^{2\pi it}\). Fix \(0<r<1\). At each boundary
point choose either the Hilbert norm or the trace norm of a prescribed
flattening, with finitely many changes around the circle. For tensor
polynomials \(Y,Z\) satisfying \(Y(-r)=Z(-r)=M\), let \(U_r(t)\)
be the chosen norm of \(Y(z)\), and \(V_r(t)\) the bilinear dual norm
of \(Z(z)\). The latter is the operator norm on each trace arc and
the Hilbert norm elsewhere.

\begin{lemma}\label{rate:poisson}
Fix any such prescription, polynomials and \(0<r<1\).
For a trace-nonincreasing sum of product Kraus branches from
\(M^{\otimes n}\) tested against \(\bar M^{\otimes m}\), the success
probability \(p\) and conditional squared fidelity \(F\) satisfy
\begin{equation}\label{rate:overlap}
 \frac12\log(pF)
 \le \int_{-\pi}^{\pi}
 \frac{1-r^2}{|z+r|^2}
 \bigl(n\log U_r(t)+m\log V_r(t)\bigr)\,\frac{dt}{2\pi}.
\end{equation}
Here \(pF=0\) if no branch succeeds, and \(\log 0=-\infty\).
\end{lemma}

\begin{proof}
Write \(K_j\) for the accepted product operators, so that
\(\sum_j K_j^*K_j\le I\). Expanding any local discards in product
bases preserves this inequality. For a finite list put
\[
 g_j(z)=\bigl(Z(z)^{\otimes m}\bigr)^T K_jY(z)^{\otimes n}.
\]
The transpose keeps \(g\) analytic, and \(\|g(-r)\|_2^2=pF\).

On a trace arc take a Schmidt expansion
\(X=\sum_i s_i u_i\otimes v_i\) across the specified cut.
Each \(K_j(u_i\otimes v_i)\) has rank at most one across that cut,
so its trace and Hilbert norms agree. The triangle inequalities in
trace norm and in \(\ell^2\) give
\[
 \left(\sum_j\|K_jX\|_1^2\right)^{1/2}
 \le \sum_i s_i
       \left(\sum_j\|K_j(u_i\otimes v_i)\|_2^2\right)^{1/2}
 \le \sum_i s_i=\|X\|_1 .
\]
The Hilbert bound follows directly from the operator inequality.
Applying these bounds to \(X=Y(z)^{\otimes n}\) and using duality
gives \(\|g(z)\|_2\le U_r(t)^nV_r(t)^m\), since the singular values
of a tensor product are the pairwise products. If \(g(-r)\ne0\),
choose a fixed unit linear functional \(\ell\) with
\(\ell(g(-r))=\|g(-r)\|_2\). The Poisson majorant of the subharmonic
function \(\log|\ell(g(z))|\) gives \eqref{rate:overlap}. The case of
zero target weight is immediate. For a countable list apply the bound
to finite sublists and take increasing limits of the target weights.
\end{proof}

\subsection{The order of the cuts}
For real polynomials \(P,Q\) use
\begin{equation}\label{rate:trials}
 Y(z)=M+(z+r)P(z)\bar M,\qquad
 Z(z)=M+(z+r)Q(z)\bar M .
\end{equation}
To read off the costs, write
\[
 x(w)=\frac{|1-w|}{\sqrt2},\qquad y(w)=\frac{|1+w|}{\sqrt6}.
\]
On the cuts \(12,23,13\), respectively, the singular values of
\(M+w\bar M\) are \(x(dw)\) once and \(y(dw)\) three times, with
\(d=1,\omega^2,\omega\) in that order. Indeed the coefficients before
division by \(\sqrt6\) are
\[
 A=1+w,\qquad B=\omega+\omega^2 w,\qquad C=\omega^2+\omega w.
\]
Two rows of the flattening contribute the same coefficient in modulus,
respectively \(A,C,B\). The remaining symmetric two-by-two block has
the other two coefficients on its diagonal and antidiagonal. A real
Hadamard change of basis gives their sum and difference. Since
\(A+B+C=0\), the sum gives the third repeated value. On cut \(23\),
for instance, \(A-B=(1-\omega)(1-\omega^2w)\), which fixes the
orientation of the upper arc.

Given \(0<a<b<1\), use cut \(12\) for \(|t|<a\pi\), cut \(23\)
for \(a\pi<t<b\pi\), and cut \(13\) for \(-b\pi<t<-a\pi\).
On these arcs set \(u=d(z+r)P(z)\), \(v=d(z+r)Q(z)\). Then
\[
 U_r=x(u)+3y(u),\qquad V_r=\max\{x(v),y(v)\}.
\]
On the remaining arcs the costs are \((1+|z+r|^2|P(z)|^2)^{1/2}\)
and its analogue for \(Q\), since \(M,\bar M\) are orthonormal.
Both costs are even in \(t\) because the polynomials have real
coefficients and the two side arcs have conjugate phases.

\subsection{Two choices of the evaluation point}
Write \(\langle h\rangle=\pi^{-1}\int_0^\pi h(t)\,dt\).
The first pair of polynomials \(P_1,Q_1\) in
Appendix~\ref{sec:certificate} gives a larger exponential constant.
The second pair \(P_2,Q_2\) reaches a smaller output ratio by moving
the evaluation point close to the Hilbert arc around \(-1\)
(Figure~\ref{fig:rate}).

\begin{figure}[tb]\centering
\begin{tikzpicture}[font=\small]
\def\R{1.15}
\foreach \cx/\ta/\tb/\er/\lab in
{0/67.5/112.5/.667/{(a) $a=\frac38,\ b=\frac58,\ r=\frac23$},
6.4/90/123.75/.86/{(b) $a=\frac12,\ b=\frac{11}{16},\ r=1-2\cdot10^{-6}$}}{
\begin{scope}[xshift=\cx cm]
\draw[black!38,line width=2.5pt] (0,0) circle (\R);
\draw[ink,line width=3pt] (-\ta:\R) arc (-\ta:\ta:\R);
\draw[sea,line width=3pt,dash pattern=on 5pt off 1.5pt] (\ta:\R) arc (\ta:\tb:\R);
\draw[ocher,line width=3pt,dash pattern=on 1.5pt off 1.5pt] (-\tb:\R) arc (-\tb:-\ta:\R);
\node[ink] at (0:1.55) {$12$}; \node[sea] at ({(\ta+\tb)/2}:1.55) {$23$};
\node[ocher] at ({-(\ta+\tb)/2}:1.55) {$13$};
\node[black!75] at (180:1.85) {Hilbert};
\fill ({-\er*\R},0) circle (1.4pt) node[above right=-1pt] {$-r$};
\node at (0,-2.25) {\lab};
\end{scope}}
\end{tikzpicture}
\caption{The two tests of Lemma~\ref{rate:means}.
The upper and lower arcs use different cuts. The second evaluation
point lies only \(2\cdot10^{-6}\) from the Hilbert arc. To make
the dot visible we have drawn it at \(-0.86\).}
\label{fig:rate}
\end{figure}

\begin{lemma}\label{rate:means}
For \(P_1,Q_1\) take \((a,b)=(3/8,5/8)\) and \(r=2/3\). Then
\begin{equation}\label{rate:center}
 \left\langle \frac{\log U_r}{|z+r|^2}\right\rangle<0.19171,
 \qquad
 \left\langle \frac{\log V_r}{|z+r|^2}\right\rangle<-0.21344 .
\end{equation}
For \(P_2,Q_2\) take \((a,b)=(1/2,11/16)\). On the trace arcs let
\(U_1,V_1\) denote the boundary costs evaluated with \(r=1\).
Put \(W=(1+\cos t)^{-1}\) and
\begin{equation}\label{rate:J}
 (J_P,J_Q)=
 \begin{cases}
 (W\log U_1,W\log V_1),&0<t<b\pi,\\
 (|P_2(z)|^2,|Q_2(z)|^2),& b\pi<t<\pi .
 \end{cases}
\end{equation}
Then \(\langle J_P\rangle<0.3417\) and
\(\langle J_Q\rangle<-0.3820\).
\end{lemma}

Appendix~\ref{sec:certificate} proves the lemma by integer arithmetic.
The second line of \eqref{rate:J} makes the integrands bounded near
\(-1\), where the Poisson kernel concentrates.

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
By \eqref{rate:overlap} and \eqref{rate:center}, the first test gives
\[
 \log(pF)\le \tfrac{10}{9}(0.19171n-0.21344m)
 \le -\tfrac{193}{450000}n< -n/2500
 \quad (m\ge 9n/10).
\]
For the second test put \(r=1-\varepsilon\), with
\(\varepsilon=2\cdot10^{-6}\), and write
\(H_r=(1-r^2)/|z+r|^2\).
On the Hilbert arc the inequality \(\log(1+s)\le s\) gives
\[
 \frac{H_r}{\varepsilon}\log U_r
 \le \frac{1+r}{2}|P_2(z)|^2\le J_P,
\]
and likewise for \(V_r,J_Q\). On the trace arcs \(W<2.3\), and
\[
 1\le\frac{H_r}{\varepsilon W}
   =\frac{1-\varepsilon/2}
          {1-\varepsilon+\varepsilon^2/|1+z|^2}
   \le 1+\varepsilon .
\]
Changing \(r\) from \(1\) moves each trial by at most
\(2.5\varepsilon\) in Hilbert norm, by the coefficient bounds in
Appendix~\ref{sec:certificate}. The trace and operator norms are
respectively \(2\)- and \(1\)-Lipschitz in Hilbert norm on four rows.
Along the trials they are at least \(1\) and \(1/2\), respectively.
Thus each logarithm changes by at most \(5\varepsilon\). At \(r=1\)
the absolute logarithms are at most \(2\), and
\(\langle W\mathbf{1}_{(0,b\pi)}\rangle<2\). Consequently the means
of \(H_r\log U_r/\varepsilon\) and \(H_r\log V_r/\varepsilon\) are
bounded by \(\langle J_P\rangle\) and \(\langle J_Q\rangle\),
respectively, plus at most
\(2[2+5(1+\varepsilon)]\varepsilon<16\varepsilon\).
We obtain
\[
 \log(pF)\le 2\varepsilon\bigl[(0.3417+16\varepsilon)n
                 +(-0.3820+16\varepsilon)m\bigr].
\]
For \(m\ge179n/200\) the right side is at most
\(-5.1744\cdot10^{-10}n<-n/(2\cdot10^9)\).
Complex conjugation of each Kraus operator preserves the trace
inequality and the target weight while reversing the roles of \(M\)
and \(\bar M\). This proves both bounds in the reverse direction.
\end{proof}

The same estimates compare the disk norms themselves. By
\eqref{disk:log} the averages of \(\log U_r,\log V_r\) against
harmonic measure at \(-r\) bound
\(\log N_{-r}(M),\log N_{-r}^{\vee}(M)\) from above, and duality gives
\(N_{-r}^{\vee}(M)N_{-r}(\bar M)\ge1\). In both tests
\(N_{-r}(M)>1\). Indeed, after moving \(-r\) to the origin, an
extremizer attaining the Hilbert lower bound \(1\) would be constant
by Parseval's identity, whereas \(M\) has trace norm greater than
\(1\) on a set of positive measure. Hence
\[
 0<\log N_{-r}(M)<\lambda\log N_{-r}(\bar M),
\]
with \(\lambda=9/10\) for the first test and \(\lambda=179/200\)
for the second. Raising each norm to its spectral power in
Theorem~\ref{thm:disk} preserves the respective comparison.

\section{Concluding remarks}\label{sec:closing}

If two laboratories exchange their labels, the conversion in the
introduction costs nothing. With labels fixed, Theorem~\ref{thm:rate}
rules out even a subexponentially small accepted weight at rate \(0.895\).
What is the supremum of the rates achievable by trace-preserving LOCC
with \(F\to1\)?

There is a separate question about the upper bound. Divide the circle
into finitely many arcs, using the Hilbert norm and the trace norms on
the three balanced cuts, with positive total trace length. For this
prescription \(\mathcal P\), let \(N_{\mathcal P}\) be the center norm.
The argument of Section~\ref{sec:rate} gives exponential decay at every
rate strictly above
\[
 R(\mathcal P)=
 \frac{\log N_{\mathcal P}(M)}{-\log N_{\mathcal P}^{\vee}(M)} .
\]
The numerator is positive by the preceding Parseval argument. The
constant dual trial \(M\) has operator norm \(1/\sqrt2\) on the trace
arcs, so the denominator is positive as well. Primal and dual trials
can be chosen independently once the prescription is fixed.

Does the infimum of \(R(\mathcal P)\) change if each balanced cut may
occupy at most one connected arc? Equality would leave only the order
and lengths of finitely many arcs to optimize. Simply repeating a
pattern does not help. Composing the extremizers of
Lemma~\ref{disk:fields} with \(z\mapsto z^d\) preserves their center
values and boundary norms, hence both center norms by duality.

One can also fix the calibration more tightly. At order \(1/2\),
can a spectral point distinguish \(M\) from \(\bar M\) while taking
the value \((D_{12}D_{23})^{1/4}\) on every unit vector flat on these
two cuts? The equal-length prescription using only these two trace
norms gives the required values. But any arrangement of just two
boundary norms depends only on their proportions
\cite[Theorem~1.1]{Qiu}. Reflection then leaves the norm unchanged.

\section*{AI statement}
OpenAI's GPT-6.3 Astra and GPT-6, Anthropic's Claude Fable 5.2 and
Claude Opus 5.5, and Google's Gemini Carbon assisted with proof
development, exposition and mathematical review. The author takes
full responsibility for all mathematical results and the contents
of this manuscript.

\clearpage
\appendix

\section{The four polynomial tests}\label{sec:certificate}

We prove Lemma~\ref{rate:means}. For each of
\(R=P_1,Q_1,P_2,Q_2\) the following block lists the coefficients
of \(10^5R(z)\) in increasing order, starting at degree zero.
Each line gives twelve consecutive integers.
{\small
\begin{verbatim}
P1 -22567 -20424  6968 14198  -1094 -6371 -2198  -726  3124  4995 -2117 -5590
      181   3207  1490   347  -2057 -3077  1388  3730   -19 -2281 -1204  -212
     1615   2285 -1068 -2869    -36  1810  1022   143 -1344 -1830   875  2346
       55  -1509  -882  -101   1145  1523  -737 -1978   -59  1287   762    74
     -981  -1292   628  1692     54 -1109  -653   -56   838  1105  -535 -1455
      -44    958   550    43   -705  -946   452  1248    30  -823  -450   -34
      579    805  -374 -1060    -15   698   351    26  -454  -673   297   883
       -2   -579  -249   -19    325   544  -214  -711    14   468   147     3

Q1  10937  12038 -3832 -6593   2350  2128 -1114   962   -29 -2272   791  1964
     -966   -726   604  -567     10  1243  -513 -1089   652   361  -403   436
      -46   -851   417   715   -505  -190   288  -369    79   638  -367  -500
      414     87  -209   327   -106  -498   336   354  -348   -15   148  -295
      129    393  -312  -242    294   -41   -96   268  -150  -306   290   149
     -243     85    47  -240    170   225  -268   -65   191  -121     5   205
     -188   -140   238   -15   -127   143   -64  -151   199    41  -184    91
       33   -132   132    46   -172    83    46  -106   117   -49   -34    31

P2 -22450 -12752 14987  5140 -12330   444  7344 -1677 -3085  -372  1982  2453
    -3331  -2371  4543   696  -3984   493  2333   -68 -1356 -1148  1803  1619
    -2759   -893  2910   -67  -2059   167  1189   571 -1191 -1170  1862   929
    -2258   -194  1863  -149  -1135  -243   884   825 -1291  -879  1755   370
    -1663     73  1109    52   -724  -539   897   771 -1330  -478  1440    29
    -1070     46   642   304   -622  -623   961   522 -1189  -134   999   -75
     -597   -121   432   453   -644  -506   917   221  -883    56   557    -9
     -302   -276   374   437   -629  -280   715    -3  -502    86   215   107

Q2  12017   7454 -7332 -2040   5531 -1385 -2281  1726  -198   -56   436 -1291
      786   1020 -1594   168   1090  -771   -30   249  -349   574  -205  -684
      844     59  -763   462    128  -280   258  -290    12   509  -512  -147
      588   -294  -176   271   -185   139    71  -390   320   183  -466   187
      195   -247   130   -50   -107   300  -199  -190   370  -117  -191   217
      -93      1   118  -233    123   177  -293    78   168  -186    76    16
     -115    188   -84  -148    232   -69  -123   155   -84     1    96  -163
       89     88  -178   100     27   -94   110   -93    24    61   -83    38
\end{verbatim}
}

\subsection{The error of the midpoint rule}
For each of the four integrands in \eqref{rate:center} and
\eqref{rate:J}, denote by \(L\) the number of equal panels on
\([0,\pi]\), and by \(B\) an upper bound on the mean absolute
derivative within the panels. For an integrand \(h\) this means
\(\pi^{-1}\sum_{\text{panels }E}\int_E |h'(t)|\,dt\le B\).
We use
\[
\begin{array}{c|rrrr}
 R & P_1 & Q_1 & P_2 & Q_2\\ \hline
 L & 2^{18}&2^{18}&2^{17}&2^{17}\\
 B & 42 & 12 & 27 & 6 .
\end{array}
\]
Every change of norm or formula is at a panel boundary. Within each
panel the integrand is absolutely continuous up to one-sided values
at the endpoints. Integrating the fundamental theorem of calculus
from each midpoint bounds the error in the mean by \(\pi B/(2L)\).

To verify the row \(B\), let \(S=(z+r)R\), with \(r=2/3\) in the
first test and \(r=1\) in the second. For
\(T(z)=\sum_k t_kz^k\) with real coefficients put
\[
 c(T)=\sum_k|t_k|,\qquad
 \|T\|_2^2=\langle|T|^2\rangle=\sum_k t_k^2,\qquad
 \|T'\|_2^2=\sum_k k^2t_k^2 .
\]
Here primes denote angular derivatives. These identities follow from
orthogonality on the circle and symmetry. Substitution gives the
following upper bounds, using \(s_k=t_{k-1}+rt_k\) for the
coefficients of \((z+r)T\) and zero outside the coefficient list.
\[
\begin{array}{c|ccccc}
 R & c(S)&\|S'\|_2&c(R)&\|R\|_2&\|R'\|_2\\ \hline
 P_1&2.5&6&-&-&-\\
 Q_1&0.9&1.5&-&-&-\\
 P_2&2.5&5.7&2.5&0.36&4.1\\
 Q_2&0.9&1.2&2.5&0.18&1.1
\end{array}
\]
Thus \(1\le U_r\le2\sqrt{1+2.5^2}<6\) and
\(1/2\le V_r\le\sqrt{1+0.9^2}<2\). Their absolute logarithms are
bounded by \(2,1\), respectively. The Lipschitz estimates in the proof
of Theorem~\ref{thm:rate} bound the absolute derivative of either
logarithm by \(2|S'|\) almost everywhere, including when the maximizing
singular value changes.

In the first test \(W_1=9/(13+12\cos t)\) increases from \(9/25\)
to \(9\), so \(\langle|W_1'|\rangle<3\). Also
\(\langle W_1^2\rangle=(1+r^2)/(1-r^2)^3<9\) by expanding
\((1+rz)^{-2}\). Cauchy--Schwarz gives the bounds
\(3\cdot2+6\cdot6=42\) and \(3+6\cdot1.5=12\).

In the second test extend \(W\) by zero off the trace arcs. Since
\(1+\cos(11\pi/16)>0.44\), we have \(W<2.3\),
\(\langle W^2\rangle\le 2.3^2(11/16)<4\), and
\(\langle|W'|\rangle<(2.3-0.5)/\pi<0.6\) within panels.
The contribution from differentiating \(|R|^2\) on the remaining
arc is at most \(2\|R\|_2\|R'\|_2\). The two bounds are therefore
\[
 1.2+4(5.7)+2(0.36)(4.1)<27,\qquad
 0.6+4(1.2)+2(0.18)(1.1)<6 .
\]

\subsection{Integer evaluation}
Let \(D=10^{30}\), and write \([v]=\lfloor Dv\rfloor/D\),
coordinatewise for complex \(v\). All other operations are exact.
For \(v\ge0\) one obtains \([\sqrt v]\) by taking the integer square
root of \(\lfloor D^2v\rfloor\) and dividing by \(D\).
The following recurrences specify the midpoint sums completely.

First tabulate \(T_j\) approximating \(\exp(i\pi j/(2L))\).
Start at \(c=0\), replace \(c\) by \([\sqrt{(1+c)/2}]\) exactly
\(\log_2 L\) times, and put \(s=[\sqrt{1-c^2}]\). Set
\[
 T_0=1,\qquad T_{j+1}=[(c+is)T_j]\quad(0\le j<4L-1).
\]
At midpoint \(j\), with \(h=2j+1\), evaluate a polynomial by
\[
 E_h\Bigl(\sum_k t_kz^k\Bigr)
   =\Bigl[\sum_k t_k T_{kh\bmod 4L}\Bigr] .
\]
For the logarithm of \(v>0\) use the recurrence
\[
 u=\left[\frac{v-1}{v+1}\right],\qquad q=[u^2],\qquad
 A_{81}=0,\qquad A_k=[1/k]+[qA_{k+2}]\quad(k=79,77,\ldots,1).
\]
Put \(\mathcal L(v)=[2uA_1]\). In the pseudocode below, \(a,b\)
have the values from Lemma~\ref{rate:means} for each test.
The \(P\) rows use the trace norm and the \(Q\) rows the dual norm
on the active arcs.
\[
\begin{array}{@{}l@{}}
 H\gets0\\
 \text{for }j=0,\ldots,L-1\text{ do}\\
 \quad h\gets 2j+1,\quad x\gets\operatorname{Re}T_h\\
 \quad\text{if test 2 and }j\ge bL\text{ then}\\
 \qquad H\gets H+D[|E_h(R)|^2]\quad\text{and continue}\\
 \quad w\gets E_h(S)\\
 \quad\text{if }j<bL\text{ then}\\
 \qquad\text{if }j\ge aL\text{ then }w\gets [(-1-i[\sqrt3])w/2]\\
 \qquad y_-\gets [\sqrt{|1-w|^2/2}],\quad
         y_+\gets [\sqrt{|1+w|^2/6}]\\
 \qquad v\gets y_-+3y_+\ \text{for }P,\quad
             v\gets\max(y_-,y_+)\ \text{for }Q\\
 \quad\text{else }v\gets [\sqrt{1+|w|^2}]\\
 \quad W_*\gets 9/(13+12x)\ \text{in test 1, or }1/(1+x)\ \text{in test 2}\\
 \quad H\gets H+D[W_*\mathcal L(v)]\\
 \text{return }H .
\end{array}
\]

The resulting integers and upper bounds for the means are
\[
\begin{array}{crr}
 \toprule
 R&H&H/(LD)+10^{-8}+11B/(7L)\text{ at most}\\
 \midrule
 P_1& 50184892470502446664777767920212629& 0.191692\\
 Q_1&-55976074517232926811178003806968030&-0.213459\\
 P_2& 44741704924959100853443301324775947& 0.341676\\
 Q_2&-50082409806211139866367731428787704&-0.382026\\
 \bottomrule
\end{array}
\]
Since \(\pi<22/7\), the quadrature error is at most \(11B/(7L)\).

\subsection{Rounding errors}
We verify the remaining allowance of \(10^{-8}\).
On \([0,1]\) the cosine half-angle map has derivative at most \(1/2\),
so the error in \(c\) is below \(2/D\).
The true sine is at least \(1/L\) by concavity. Rationalizing the
difference of square roots bounds the error in \(s\) by
\((4L+1)/D<10^{-21}\). Thus the step has complex error below
\(\delta=2\cdot10^{-21}\). Starting from zero, the error bound
is multiplied by \(1+\delta\) and increased by at most
\(\delta+2/D\) at each update. After \(4L\) updates it is below
\(10^{-13}\). The coefficient bounds give error below
\(3\cdot10^{-13}\) in each polynomial. Phase rounding adds less
than \(10^{-25}\). By the norm Lipschitz bounds, even with the
square-root floors the errors in \(v\) and in the squared moduli
are below \(10^{-11}\). The weight errors are below \(10^{-10}\),
since the exact denominators are at least \(1\) and \(0.44\), respectively.

The rounded norm lies between \(0.49\) and \(6\), so \(|u|<0.72\).
The tail of \(2\operatorname{atanh}u\) beyond degree \(79\) is bounded by
\(2(0.72)^{81}/(81(1-0.72^2))<10^{-11}\).
Rounding the argument costs at most \(5/D\) by the derivative bound.
The exact inner sums are below \(3\) by geometric summation.
Each update contracts the previous error and adds at most \(5/D\),
including the rounding of \(q\). With the final floor, the norm
error (the log derivative is below \(3\)) and multiplication by the
weight, the absolute error per summand before scaling by \(D\)
is below \(10^{-8}\). The last column proves Lemma~\ref{rate:means}.
\end{document}